\documentclass[10pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{xcolor,booktabs,titlesec}
\definecolor{navy}{HTML}{15354C}
\definecolor{teal}{HTML}{006B68}
\usepackage[colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal,
  pdftitle={Two conjectures on sums with no summand dividing another},
  pdfauthor={Mo Li}]{hyperref}
\titleformat{\section}{\large\sffamily\bfseries\color{navy}}{}{0pt}{}
\titlespacing*{\section}{0pt}{10pt plus 1pt}{4pt}
\newtheorem*{theorem}{Theorem}
\begin{document}
\noindent{\LARGE\sffamily\bfseries\color{navy}
Two conjectures on sums with\\[2pt] no summand dividing another\par}
\vspace{6pt}
\noindent{\large\sffamily\bfseries\color{teal}Mo Li\par}
\noindent{\sffamily\small AI collaboration with ChatGPT (OpenAI)\par}
\noindent{\color{teal}\rule{\linewidth}{0.8pt}}\par
\vspace{4pt}
\noindent\textbf{Abstract.}
For integers \(q\ge 4\) and \(L\ge 1\), the number \(q^L-1\)
cannot be written as a sum of terms \(q^a+(q^2)^b\) with nonnegative integer
exponents and no summand dividing another. A digit-sum argument gives infinite
families of counterexamples to two conjectures of Zhi-Wei Sun.

\section*{The two conjectures}
Fix integers \(k,m>1\). An \emph{admissible representation} is a finite sum
of terms \(k^a+m^b\), where \(a,b\) are nonnegative integers and no summand
divides any other summand. In particular, a summand cannot occur twice.

In May 2023, Sun proposed the two assertions below. Each appears as
Conjecture~3 in the comments of its respective OEIS entry. Conjectures~1
and~2 in those entries impose different conditions.

\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lllc c@{}}
\toprule
\textbf{OEIS} & \textbf{Condition} & \textbf{Claim for all large \(n\)} &
\textbf{\((k,m)\)} & \textbf{Exceptions}\\
\midrule
\href{https://oeis.org/A362743}{A362743} & \(km\) even & Every \(n\) is representable & \((4,16)\) & \(4^L-1\)\\
\href{https://oeis.org/A362861}{A362861} & \(k,m\) odd & Every even \(n\) is representable & \((5,25)\) & \(5^L-1\)\\
\bottomrule
\end{tabular*}
\end{center}

\section*{A common obstruction}
\begin{theorem}
For integers \(q\ge4\) and \(L\ge1\), the number \(q^L-1\) has no admissible
representation with bases \(q\) and \(q^2\).
\end{theorem}
\begin{proof}
Suppose an admissible sum equals \(q^L-1\). Each term is a sum of two powers
of \(q\). Ordering their exponents, write it as
\[
 q^a+(q^2)^b=q^h(1+q^d),\qquad h=\min\{a,2b\},\quad d=|a-2b|.
\]
Both exponents \(a,2b\) are less than \(L\), since a power with exponent
at least \(L\) already exceeds the target. Thus \(d\) takes only the values
\(0,\ldots,L-1\). For a fixed \(d\), the term with smaller \(h\) divides
the one with larger \(h\), and equal values of \(h\) give identical terms.
There can be at most one term per difference, hence at most \(L\) summands.

These summands supply at most \(2L\) powers of \(q\). Each contributes one
unit to the base-\(q\) digit sum before carrying. Every carry replaces \(q\)
units in one position by a single unit in the next, decreasing the digit sum
by \(q-1\). The final digit sum is therefore at most \(2L\). Yet \(q^L-1\)
has \(L\) digits all equal to \(q-1\), so its digit sum is
\((q-1)L>2L\), a contradiction.
\end{proof}

\noindent
For \(q=4\), the product of the bases is even. For \(q=5\), both bases are
odd and \(5^L-1\) is even. In each case the exceptions exceed any fixed
threshold as \(L\) grows.

For example, with \(q=4\) and \(L=3\) the target is \(63=(333)_4\).
Its digit sum is nine, but even three admissible summands could supply
only six powers of four.

\section*{Verification and provenance}
The \href{https://github.com/ZzxsA/GPT-Proof/tree/566d227059b2d3fbbcc8e0933c0b2469e741df1e/proofs/shared/sun-antichain}{Lean development}
proves the digit bound and the general obstruction.
The formal statements for
\href{https://github.com/ZzxsA/GPT-Proof/blob/566d227059b2d3fbbcc8e0933c0b2469e741df1e/proofs/sun-a362743/A362743.lean}{A362743} and
\href{https://github.com/ZzxsA/GPT-Proof/blob/566d227059b2d3fbbcc8e0933c0b2469e741df1e/proofs/sun-a362861/A362861.lean}{A362861}
include the threshold quantifiers and parity conditions. An independent
\href{https://github.com/ZzxsA/GPT-Proof/blob/566d227059b2d3fbbcc8e0933c0b2469e741df1e/proofs/shared/sun-antichain/verify_sun.py}{Python program}
checks small targets directly.

For A362743,
\href{https://github.com/oeis/oeisdata/blob/7e45c6ddfc7eb4b7cfc665a2ae0c0d3d975af266/seq/A362/A362743.seq}{revision 16}
(May~2, 2023) allowed all pairs of bases greater than one.
\href{https://github.com/oeis/oeisdata/blob/f98dbe962d868d86e0710e56a738dcfca0f2b849/seq/A362/A362743.seq}{Revision 22}
(May~6) added the even-product condition, which \((4,16)\) satisfies.

A search of the OEIS entries, their available revisions and public material
indexed by identifier and statement found no earlier explicit counterexample to either
conjecture as of November~27, 2026. The paper cited by Sun,
P.~Erd\H{o}s and M.~Lewin,
\href{https://doi.org/10.1090/S0025-5718-96-00707-7}{\emph{\(d\)-complete sequences of integers}},
Math. Comp. \textbf{65} (1996), 837--840, considers products of powers as summands.
\end{document}